\documentclass[11pt]{amsart}
\usepackage{amssymb,enumitem}
\usepackage[hidelinks]{hyperref}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\A}{\mathcal A}
\newcommand{\B}{\mathcal B}
\newcommand{\ind}{\mathbf 1}
\newcommand{\cv}{\xrightarrow{\rm law}}
\DeclareMathOperator{\Poi}{Poi}
\DeclareMathOperator{\Span}{span}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\newtheorem{main}{Theorem}

\title[The closest divisor ratios]{A Poisson limit for the closest divisor ratios of a random integer}
\hypersetup{pdftitle={A Poisson limit for the closest divisor ratios of a random integer},pdfauthor={Ian D'Ambrosio}}
\author[Ian D'Ambrosio]{Ian D'Ambrosio\\[3pt] \normalfont\small Nth Research Collective}
\date{December 27, 2026}

\begin{document}
\begin{abstract}
Choose an integer $n$ uniformly up to $x$. We count distinct ratios of divisors just above one. On the scale $\log n/\tau(n^2)$ their logarithms converge to a Poisson process with a random rate. We express the rate as a density at zero, conditional on the limiting prime sizes. A weight on the smaller divisor changes the limit of the closest gap. At the critical exponent its negative logarithm, suitably scaled, converges to the maximum of Brownian motion. Both proofs use an estimate on how long a random matrix can take to acquire full rank.
\end{abstract}
\maketitle
\section{Two laws for close divisors}
For $n=12$ the pairs $(2,3)$ and $(4,6)$ give the same ratio. Count it once. After cancellation each prime power $p^a\parallel n$ contributes an exponent between $-a$ and $a$. Thus there are
\[
 M(n)=\tau(n^2)=\prod_{p^a\parallel n}(2a+1)
\]
signed choices, including the all-zero choice. Unique factorization and inversion leave $(M(n)-1)/2$ distinct ratios above one. Their logarithms lie in $(0,\log n]$. Do the first few arrive independently on the scale $\log n/M(n)$?

To count several arrivals, put their signed choices in separate rows, with one column per prime, largest primes first. If the first columns have rank $r$, varying their prime logarithms moves the vector of sums in only $r$ independent directions. Sum the difference between the number of rows and the rank over all prefixes. We call this sum the \emph{rank delay}. Theorem~\ref{rank} bounds the probability of a prescribed sequence of spans in terms of this delay.

The answer depends on what we observe about $n$. A large prime contributes a large step to the signed sum. Even in the limit, its size affects the density of sums near zero. We first describe the random list of step sizes.

Let $U_1>U_2>\cdots$ be the points of a Poisson process of intensity $du/u$ on $(0,1]$. Put $S=\sum_i U_i$. Define $P$ to have the law of $(U_i/S)_i$ conditional on $S\le1$. Indeed $\E S=1$ and $S$ is nonconstant. For a positive summable sequence $v$, let $f_v$ denote the continuous density, when it exists, of $\sum_i D_iv_i$ for independent uniform digits $D_i\in\{-1,0,1\}$. We prove below that $0<f_P(0)<\infty$ almost surely.

\setcounter{main}{2}
\begin{main}[Distinct ratios]\label{arith}
Choose $n$ uniformly from $2$ through $\lfloor x\rfloor$. Put $\mathcal R(n)=\{d'/d:d,d'\mid n,\ d'>d\}$. As $x\to\infty$,
\begin{equation}\label{cox}
 \sum_{r\in\mathcal R(n)}\delta_{M(n)\log r/\log n}
 \cv \operatorname{PPP}(f_P(0)\,du)\quad\text{on }[0,\infty).
\end{equation}
Jointly with the process, the decreasing list of $\log p/\log n$ for distinct primes dividing $n$ converges to $P$. We use vague convergence for measures and $\ell^1$ convergence for lists padded with zeros. Conditional on $P$, the limiting process is homogeneous Poisson. Put $E(n)=\min_{r\in\mathcal R(n)}\log r$. For $u\ge0$,
\[
 \lim_{x\to\infty}\P\{M(n)E(n)>u\log n\}=\E\exp(-u f_P(0)).
\]
\end{main}

Erd\H os and Hall \cite{EH} and Maier and Tenenbaum \cite{MT} studied the order of the closest gap. Raouj, Stef and Tenenbaum \cite{RST} obtained a Gaussian law on a logarithmic scale. Normalizing by the observed $M(n)$ retains the smaller fluctuations in \eqref{cox}.

\subsection{A penalty for large divisors}
Erd\H os and Hall \cite[p.~304]{EH} proved the $o(x)$ estimate below for each fixed $\varepsilon>0$ with
\[
 \eta(x)=3^{-(1+\varepsilon)\sqrt{2\log\log x\,\log\log\log\log x}}.
\]
They wrote in Remark (iii): ``But it is not clear that our $\eta(x)$ is the most slowly decreasing function of $x$ which will do.''
For $d>x^\delta$ with fixed $\delta>0$, their Remark (ii) already allows any positive function tending to infinity in place of $\sqrt{\log\log\log\log x}$. We remove this restriction on the size of $d$ and give the limiting law. We use natural logarithms and compare conventions for small divisors at the end of the proof.
\begin{main}[Small divisors]\label{EHthm}
For the same random integer put $\alpha=\log 3-1$, $T=\log\log x$ and
\[
 R(n)=\min_{\substack{d,d'\mid n\\2\le d<d'}}(d'/d-1)(\log d)^\alpha,\qquad \min\varnothing=+\infty.
\]
For standard Brownian motion $B$,
\[
 \frac{-\log R(n)}{(\log3)\sqrt T}\cv\sup_{0\le t\le1} B(t)\stackrel{\rm law}{=}|N(0,1)|.
\]
For $0<\eta(x)\le1$, the number of integers $n\le x$ with divisors satisfying
\[
 2\le d<d'<d\big(1+\eta(x)(\log d)^{1-\log3}\big)
\]
is $o(x)$ if and only if $\log(1/\eta(x))/\sqrt T\to\infty$.
\end{main}
Necessity already follows from \cite[Theorem 1.1]{RST}. Let $E(n)$ be the least positive logarithmic gap between divisors. For fixed $K>0$, a positive limiting proportion satisfy
\[
 E(n)<(\log x)^{-\alpha}\exp(-(K+1)\sqrt T).
\]
Indeed, the Gaussian law gives this on discarding $n<\sqrt x$, since $\log\log n=T+O(1)$ elsewhere. Such a gap cannot start at $1$ for large $x$. Thus $R(n)\le 2E(n)(\log x)^\alpha<\exp(-K\sqrt T)$, which suffices along any subsequence with $\log(1/\eta(x))\le K\sqrt T$.

At a prime cutoff $y$, the typical logarithm of the number of signed choices grows like $(\log3)\log\log y$. The range of the sums and the penalty together cost $(1+\alpha)\log\log y$. These terms cancel. The remaining prime count fluctuations explain why the maximum over cutoffs appears.

\subsection{The density needed for the ratio law}
Successive ratios of the Poisson points are independent uniforms by the logarithmic change of variable. Their mean logarithmic contraction is one, strictly below $\log3$. Gounder and Schmidt \cite{GS} proved the sharp interval threshold below. We give a proof here because the density estimate also supplies the random rate in Theorem~C.

For fair binary digits and uniform random contractions, Baker, Koivusalo, Troscheit and Zhang \cite{BKTZ} studied Fourier decay and interior. The more general question of Peres, Simon and Solomyak \cite[Question 1]{PSS} reads:
\begin{quote}
Is the condition $\log m>2|\chi(\eta)|$ in Corollary 2.5(a) for the random set $S_{\bf y}$ to contain an interval almost surely, sharp? Perhaps, $\log m>|\chi(\eta)|$ is already sufficient? This would mean that as soon the random set $S_{\bf y}$ has positive Lebesgue measure, it has non-empty interior (almost surely). This is interesting, in particular, for the example considered by Arratia, see Proposition 1.2.
\end{quote}
Our interval result requires a density for the multiplier. We draw no conclusion about sufficiency for singular laws.
Let $\A\subset\R$ have $m\ge2$ elements. Let $Y_i$ be independent copies of a positive variable with a density, $\E|\log Y|<\infty$ and $\chi=-\E\log Y>0$. Set $A_0=1$, $A_j=\prod_{i=1}^jY_i$ and $\pi_Y(z)=\sum_{j\ge1}A_{j-1}z_j$ on $\A^\N$. The strong law gives uniform convergence almost surely. For a fixed probability law $\mu$ on words, independent of $Y$, assume
\begin{equation}\label{wb}
 \sup_{w\in\A^n}\mu[w]\le Ce^{-hn}\quad(n\ge1),\qquad C\ge1,\quad h>0,
\end{equation}
where $[w]$ specifies the first $n$ digits.
\setcounter{main}{0}
\begin{main}[Smoothing and intervals]\label{smooth}
If $h>\chi$, then $(\pi_Y)_*\mu$ almost surely has a compactly supported H\"older continuous density. The image of any fixed closed subshift of topological entropy greater than $\chi$ almost surely contains a nondegenerate interval. For the full shift this holds exactly when $\log m>\chi$. Otherwise its image almost surely has length zero.
\end{main}

Peres, Simon and Solomyak \cite[Corollary 2.6]{PSS} already proved zero length at equality. They require only that the multiplier be nonconstant, not that it have a density, under the same logarithmic assumptions. B\'ar\'any and Rams \cite[Theorem 1.1]{BR} obtain H\"older densities under dimension and noise hypotheses in a different model. They use independent perturbations at distinct vertices of the word tree. Here all vertices at a given depth share one multiplier.

Gounder and Schmidt \cite{GS} state the density conclusion under \eqref{wb} and give a compact-set criterion for interior. Their proof also bounds the probability of a prescribed rank profile by exposing pivot rows. We make no priority claim for this method or for Theorem~\ref{smooth}.

\subsection{How the arguments fit together}
For several signed sums, place their digits in rows. Early independent columns allow a change of variables with a controlled density. Late independence costs probability because the initial words must satisfy linear constraints. Section~\ref{rd} quantifies this cost for dependent digits. We use it first for Fourier moments and then for local counts.

Ford, Green and Koukoulopoulos \cite{FGK} use flags and entropy for equal sums. Borgs, Chayes, Mertens and Nair \cite{BCMN} study local Poisson limits for number partitioning. Green and Sawhney \cite[Lemma~9.1]{GreenSawhney} count binary matrices by the columns where the rank increases. Our estimate for dependent digits instead charges each row for its whole constrained prefix.

The closest methodological comparison here is the binary divisor analysis of Gounder and Schmidt \cite{GSwin}. Their argument uses rank profiles, a row for the total, and conditional factorial moments. Here the rows are ternary. We must separate distinct ratios even when the large primes give identical rows. The small primes then distinguish the sums.

\section{The rank delay theorem}\label{rd}

The rank delay bounds the cost of a prescribed flag. The frequency
estimate compares that cost with the volume of its possible frequencies.
Block conditioning then turns large inner products into Fourier decay,
and even moments give the density. The full-support flag bound supplies
the arbitrary power needed in the frequency estimate. The density gives
the interval assertion. A recursion for length proves necessity, and the last
subsection establishes positivity at zero for the ternary Poisson law.

Let $q$ independent words of length $n$ have a common law satisfying
\eqref{wb} through length $n$. Write $X_i\in\A^q$ for column $i$.
For a fixed erasure set $J\subset[1,n]\cap\Z$, put
\[
 V_i=\Span\{X_\ell:\ell\le i,\ \ell\notin J\},\qquad V_0=0.
\]
All spans are real. A flag is a possible deterministic sequence of
these nested spaces, and its delay is
\[
 D_n=\sum_{i=1}^n(q-\dim V_i).
\]
When a fixed coordinate $1$ is appended to each column, use ambient
dimension $q+1$ in the delay.

\begin{thm}[Rank delay]\label{rank}
For a prescribed flag and fixed erasure set,
\begin{equation}\label{delay}
 \P(\text{flag})\le C^q m^{q|J|}e^{-hD_n}.
\end{equation}
With an additional fixed coordinate $1$, the same bound holds with
the extra factor $e^{h|J|}$. Without erasures, for every $s<h$,
$\E e^{sD_n}$ is bounded uniformly in $n$ for each fixed $q$.

For every $K>0$ there are arbitrarily large even $q$ and a $\delta>0$
such that, for $|J|\le\delta n$, the probability of any prescribed
flag whose last space is perpendicular to a vector with every coordinate
nonzero is at most $e^{-Kn}$ for all sufficiently large $n$. This last
assertion uses ordinary columns, without a fixed coordinate.
\end{thm}

\begin{proof}
The first bound charges each row for its entire constrained prefix,
not for individual digits. Choose coordinate functionals that are
independent on each space in the flag, extending the earlier choices
when the rank increases. Such an extension exists because the common
kernel of the chosen restrictions contains a nonzero vector whenever
more coordinates are needed.

Admit a row at the first time $t$ when its coordinate is chosen. Put
$t=n+1$ for a row never chosen. At every retained time before $t$, the
previously admitted coordinates determine this row's entry. Expose
whole rows in order of admission. For each history, at most $m^{|J|}$
prefixes of length $t-1$ satisfy these necessary conditions. Thus the
next row costs at most $C m^{|J|}e^{-h(t-1)}$. The rows are independent
before conditioning on the flag. The sum of the prefix lengths is
$D_n$, which proves \eqref{delay}.

For the extra deterministic coordinate, admit it at the first retained
time. Its delay is at most $|J|$, including when every column is erased.
The prefix bounds for the random rows are unchanged. For fixed $q$ and
alphabet, only finitely many spaces and chains of spaces can occur. If
the delay is $d$, each rank jump occurs by time $d+1$. Hence there are
at most $C_{q,\A}(1+d)^{q+1}$ flags with delay $d$. Summing the flag
bound proves the exponential moment statement.

For the final assertion fix a vector $a$ with no zero coordinates.
Suppose the event $a\cdot X_i=0$ for all $i\notin J$ has
probability at least $e^{-Kn}$. Let $Q$
be the original array law conditioned on that event. Write $Q_i$ for
the conditional column law given the past under $Q$. The relative
entropy of $Q$ from the original array law is at most $Kn$, while the
entropy of $Q$ is
at least $qhn-q\log C-Kn$.

At time $i$, given the past columns, let $p_\ell$ be the original
conditional law of row $\ell$, and let $r_\ell$ be the corresponding
conditional marginal under $Q$. The original conditional column law is
$\prod_\ell p_\ell$. The chain rule, entropy subadditivity, and
nonnegativity of relative entropy give
\[
 \sum_i\E_Q D_{\rm KL}(Q_i\Vert\textstyle\prod_\ell p_\ell)\le Kn,
 \qquad
 \sum_\ell D_{\rm KL}(r_\ell\Vert p_\ell)
 \le D_{\rm KL}(Q_i\Vert\textstyle\prod_\ell p_\ell).
\]
Choose $\delta<h/(8\log m)$, and take $q\ge8K/h$ and
$n\ge8\log C/h$. The expected sum of marginal entropies at retained
times is at least $qnh/2$. With $\beta=h/(4\log m)$, at least
$\beta qn$ time-row pairs in expectation have entropy at least $h/4$.
Compactness gives a constant $c>0$, depending only on $h,m$, such that
these marginals have largest atom at most $1-2c$.

If the largest atom of the corresponding original law exceeds $1-c$,
coarsen both laws to that atom and its complement. The binary relative
entropy is then at least $2c^2$. Thus the divergence budget excludes at
most $Kn/(2c^2)$ such pairs in expectation. For
$q\ge K/(\beta c^2)$, at least $\beta qn/2$ pairs remain. Consequently,
time-history pairs of total measure at least $\beta n/4$ have at least
$\beta q/4$ original digits whose largest atom is at most $1-c$.

Each such digit contains a fair two-point component of weight at least
$c/m$. Activate these components independently. The expected number
activated is at least $\beta cq/(4m)$, and Chebyshev's inequality bounds
the probability of fewer than half that number by $O(1/q)$. Conditional
on the other digits, order each activated pair by its contribution to
the dot product with $a$. Equal sums form an antichain, because every
coordinate of $a$ is nonzero. Sperner's bound therefore gives probability
$O(q^{-1/2})$ for the hyperplane, uniformly in $a$.

The resulting bound is $B/\sqrt q$, where $B$ depends only on
$h,m$. Under $Q$, each retained column lies in the hyperplane almost
surely. The relative entropy of its conditional law is therefore at
least $\log(\sqrt q/B)$, by coarsening to the hyperplane and its
complement. Integrate this bound over the time-history set above. Choose
even $q$ large enough that
\[
 \frac{\beta}{4}\log(\sqrt q/B)>K.
\]
This contradicts the divergence budget. For a prescribed flag choose
one normal to its last space. No union over normals is needed. The
choices of $q$ can be arbitrarily large.
\end{proof}

\subsection{A frequency estimate}
For $R>0$ put
$\mathcal B_R=\{\xi\in\R^q:R/2\le|\xi_\ell|\le2R\ \forall\ell\}$.

\begin{lem}\label{freq}
Let $h>\chi>0$. For every $L>0$ one can choose an even $q$,
$\sigma>0$, $\delta>0$ and
$n=\lfloor(1-\sigma)\log R/(\chi+\sigma)\rfloor$ such that, for all
sufficiently large $R$,
\[
 \int_{\B_R}\P\left\{
 |\xi\cdot X_i|\le R^{\sigma/2}e^{(\chi+\sigma)i}
 \text{ for at least }(1-\delta)n\text{ of }i\le n
 \right\}\,d\xi\le R^{-L}.
\]
The assertion applies to any word law obeying \eqref{wb} with fixed
$C,h$.
\end{lem}

\begin{proof}
The order of choices is $\rho$, then $K$, then $q$, then $\sigma$,
then $\delta$. Only after these choices does $R$ tend to infinity.
Choose $0<\rho<1$ with $(1-\rho)h>\chi$.

Fix an erasure set and a flag. Every retained inner product divided by
$R$ is at most $R^{-\sigma/2}$. For fixed $q$ the alphabet gives only
finitely many possible column spans. Inverting a basis of each span
therefore has uniformly bounded cost. If the corresponding frequency
region is nonempty for arbitrarily large $R$, a limit point of $\xi/R$
is a normal to the final span. Each coordinate has absolute value
between $1/2$ and $2$. The finitely many spans make the threshold on
$R$ uniform. Apply $\min(u,v)\le u^{1-\rho}v^\rho$ to the two estimates
of Theorem~\ref{rank}. The flag probability is at most
\[
 C^q\exp\{q|J|\log m-(1-\rho)hD_n-\rho Kn\}.
\]

For a realized matrix, let $t_1,\ldots,t_r$ be the times of its first
independent retained columns. Use their inner products as $r$ frequency
coordinates and complete them with coordinate functionals. Since the
alphabet and $q$ are fixed, the inverse determinants are uniformly
bounded. The frequency volume is at most
\[
 C_{q,\A}R^{q-r+r\sigma/2}
 \exp\left((\chi+\sigma)\sum_{\ell\le r}t_\ell\right).
\]
Here $D_n=(q-r)n+\sum_{\ell\le r}(t_\ell-1)$ and
$\log R-(\chi+\sigma)n\le\sigma\log R+\chi+\sigma$. After subtracting
$(\chi+\sigma)D_n$ from the logarithm of the volume, the remaining
terms are at most
\[
 (q-r)\bigl(\log R-(\chi+\sigma)n\bigr)
 +\frac{r\sigma}{2}\log R+r(\chi+\sigma)+O_{q,\A}(1).
\]
Thus the volume is at most
$C_{q,\A,\chi,\sigma}R^{2q\sigma}e^{(\chi+\sigma)D_n}$.
This bound is uniform over matrices with the flag, so it can be combined
with the flag probability by Fubini.

Choose $K$ so that $\rho K>4(\chi+1)(L+2)+4$, and then choose $q$ from
Theorem~\ref{rank}. Choose $\sigma>0$ so that $2q\sigma<1$,
$\chi+\sigma<(1-\rho)h$, and eventually
$n\ge\log R/(2(\chi+1))$. Finally decrease $\delta$ until
$q\delta\log m<1$ and the rank theorem applies. There are at most
$2^n$ erasure sets and $O_{q,\A}((n+1)^{q+1})$ flags for each. The
resulting bound is at most a constant times
\[
 (n+1)^{q+1}R\exp\bigl((\log2+1-\rho K)n\bigr)=o(R^{-L}).
\]
No alphabet constant needs to be uniform as $q$ grows.
\end{proof}

\section{Smoothing with shared randomness}\label{shared}

We prove Theorem~\ref{smooth}. First use the series
$\sum_{i\ge1}A_i z_i$. Its law is a dilation by $Y_1$ of the original
projection in the shifted environment. The almost sure statements are
equivalent for these two conventions. Throughout, the word law is fixed
before the probability-one assertion for the multipliers.

\subsection{Conditioning on blocks}
Write $Z_i=\log Y_i$. Divide the increments into blocks of a fixed
length $b\ge2$, and condition on the sum in each block. The interiors
of different blocks are then independent. In a block starting just
after index $j$, the vector
\[
 (A_{j+1}/A_j,\ldots,A_{j+b-1}/A_j)
\]
has a conditional density almost surely. Partial sums and the full sum
form an invertible triangular change of variables, and exponentiation
is a smooth change of variables on the interior.

For every $\eta,\gamma>0$, the Riemann--Lebesgue lemma gives a finite
$H$ such that, except for block sums of probability below $\gamma$, the
conditional characteristic function has modulus at most $\eta$ outside
the ball of radius $H$. Its supremum can be taken over rational
frequencies by continuity.

Fix $L=12$ in Lemma~\ref{freq} and take its $q,\sigma,\delta$. Choose
$b$ with $1/b<\delta/8$, then $\gamma<\delta/16$. Next choose a fixed
$\eta>0$ such that
\[
 \frac{\delta\log(1/\eta)}{4b(\chi+1)}>q+13.
\]
Only after fixing $\eta$ choose the corresponding $H$. Finally let the
dyadic scale $R$ tend to infinity. None of these parameters depends on
$R$.

For almost every sequence of block sums, the following hold for all
large dyadic $R$. Among the first $n$ digits, the endpoints, the final
incomplete block, and the bad blocks occupy fewer than $\delta n/2$
positions. Also, at every block start $j\le n$,
\[
 A_j\ge R^{-\sigma/4}e^{-(\chi+\sigma)j}.
\]
The strong law for block sums and bad-block indicators gives both
claims. The factor $R^{-\sigma/4}$ absorbs finitely many initial
exceptions. Call their intersection $G_R$. It depends only on the
block sums.

Fix $q$ words and $\xi\in\B_R$. On $G_R$, outside the event in
Lemma~\ref{freq}, more than $\delta n$ indices have large inner products.
Fewer than $\delta n/2$ of them are discarded, and each block contains
at most $b$ indices. Thus at least $\delta n/(2b)$ good full blocks have
an interior frequency coordinate satisfying
$A_j|\xi\cdot X_i|>R^{\sigma/4}$. Once $R^{\sigma/4}>H$, the conditional
expectation of
\[
 \exp\left(-2\pi i\sum_{i\ge1}A_i\,\xi\cdot X_i\right)
\]
has modulus at most $\eta^{\delta n/(2b)}$. The endpoints are fixed by
the block sums. Unexamined blocks contribute at most one in modulus,
and bounded convergence passes the product argument to the infinite
sum. The choice of $\eta$ gives
$(4R)^q\eta^{\delta n/(2b)}\le R^{-12}$ for all large $R$.

\subsection{From moments to a continuous representative}
Choose a smooth real even function $\phi$ equal to one on $[-1,1]$
and zero off $[-2,2]$. Let $\nu$ be the conditional law of the series
starting at $A_1$, and let $g_R$ be the inverse transform of
$\psi_R\widehat\nu$, where
$\psi_R(\xi)=\phi(\xi/R)-\phi(2\xi/R)$. The function $g_R$ is real.
Since $q$ is even,
\[
 |g_R(x)|^q=\int_{\B_R}e^{2\pi i x\sum_\ell\xi_\ell}
 \left(\prod_\ell\psi_R(\xi_\ell)\right)
 \E_{\rm words}\exp\left(-2\pi i\sum_i A_i\,\xi\cdot X_i\right)d\xi.
\]
Integrate first over the conditional block interiors. The exceptional
frequency integral and its complement each cost $O(R^{-12})$. Hence
\[
 \sup_x\E[\ind_{G_R}|g_R(x)|^q]\ll_q R^{-12}.
\]
The exchanges use bounded integrands on bounded frequency sets.
Deterministically, $\|g_R'\|_\infty=O(R^2)$.

On a fixed compact interval use a grid of mesh $R^{-4}$. Markov's
inequality with threshold $R^{-1/q}$ bounds the grid failure probability
on $G_R$ by $O(R^4R R^{-12})=O(R^{-7})$. The derivative contributes
$O(R^{-2})$ between grid points. Borel--Cantelli and eventual occurrence
of $G_R$ give $\|g_R\|_\infty=O(R^{-1/q})$ on the interval along dyadic
scales. Bad scales need not have summable probabilities. Take a
countable exhaustion by compact intervals.

The telescoping series, including its low-frequency term, converges
locally uniformly to a continuous density because it converges to
$\nu$ in distributions. Interpolation with the derivative bound gives
local H\"older continuity of every order $\theta<1/(2q+1)$: the relevant
seminorms are $O(R^{2\theta-(1-\theta)/q})$ and are summable. Almost
sure compact support makes the density globally H\"older.

\subsection{Intervals and necessity}\label{extras}
Let $N_k$ count the length-$k$ prefixes in the closed subshift $\Gamma$,
with $N_0=1$. Choose $h$ strictly between $\chi$ and the topological
entropy $\lim_k k^{-1}\log N_k$. Take successive record times $n$ of
the unbounded sequence $N_n e^{-hn}$. At each such time put equal mass
on one extension in $\Gamma$ of each length-$n$ prefix. By shift
invariance, a given length-$k$ prefix, $k\le n$, admits at most
$N_{n-k}$ continuations to length $n$. Its mass is therefore at most
$N_{n-k}/N_n\le e^{-hk}$. Compactness gives a weak subsequential limit
on $\Gamma$. Since cylinders are clopen, this limit satisfies \eqref{wb}. A
nonnegative continuous density of integral one is positive on an
interval, and $\pi_Y(\Gamma)$ is compact.

For the full shift let $L$ be the Lebesgue measure of its compact image
and $L'$ the same quantity after shifting the environment once.
The image is a union of $m$ translates of the shifted image scaled by
$Y_1$. Hence $Y_1L'\le L\le mY_1L'$. Positivity is a tail event.
If it has positive probability, it holds almost surely. Then
\[
 \log Y_1\le \log L-\log L'\le \log(mY_1).
\]
The middle difference is integrable and has mean zero. Indeed, clipping
both logarithms to $[-M,M]$ gives mean difference zero by stationarity
and cannot increase the absolute difference. Apply dominated convergence.
Thus $\log m\ge\chi$. At equality the upper bound holds with equality
almost surely. Since $L'$ is independent of $Y_1$, the characteristic
function of $\log L$ satisfies
\[
 \varphi(t)=\varphi(t)\,\E e^{it\log(mY_1)}.
\]
This is impossible. The factor $\varphi(t)$ is nonzero near zero,
whereas $\log(mY_1)$ has a density and its characteristic function has
modulus strictly below one for every nonzero $t$.

\subsection{A density strictly positive at the origin}\label{pos}
Let $\A=\{-1,0,1\}$ with the uniform law, and let $U$ be the decreasing
points of a Poisson process of intensity $du/u$ on $(0,b]$, where
$b>0$. The preceding smoothing result gives a H\"older density $f_U$,
since $h=\log3>1=\chi$. We show that $f_U(0)>0$ almost surely.

First take $b=1$ and split at $c=1/4$. With positive probability the
tail below $c$ has total mass greater than $2c$: for example, it can
have five points in $(c/2,c]$. Its support then contains a point in
$(c,1)$, obtained by adding positive terms until first exceeding $c$.
Every neighborhood of that point has positive mass. Thus the continuous
symmetric tail density is positive on some open subinterval of $(c,1)$.
Independently, there can be exactly one point above $c$, whose location
has positive density throughout $(c,1)$. The convolution formula gives
positive probability that $f_U(0)>0$.

Deleting the first point and rescaling leaves the same law for the
successive ratios. Positivity at zero for a rescaled tail implies it
for the original sum, since the omitted digits can all be zero. The
ergodic theorem for the iid shift gives probability one. Dilation gives
the assertion for every $b>0$. It also persists after normalizing by
the positive finite total, including under conditioning on its being at
most one.

\section{A local Poisson theorem for random sums}\label{local}

We turn to a second use of rank delay. The volume now comes from
solving a system of equations for the random lengths. The application to
integers requires a fine terminal perturbation and a restriction on the sum
of the lengths. The restriction costs a full dimension. Gounder and Schmidt
use related rank profiles, prescribed-total density identification, and
conditional factorial moments for binary divisor windows \cite{GSwin}.
The proof fixes a count restriction and bounds the density obtained by
solving for pivot lengths. Rank delay controls the bound, and the separation
condition removes dependent label tuples. The full-rank limit gives tested
factorial moments. We identify their density at total one and recover the
conditional Poisson law before removing the count restriction.

\subsection{The probability space}
Use $b=1$ or $2$. In the shells
$I_j=(be^{-j-1},be^{-j}]$, $j\ge0$, take independent counts
$C_j$ of law $\Poi(1)$ and, conditionally on these counts, independent
points of density $1/u$ in their respective shells. Within shells
give them arbitrary independent random order. The resulting list is
$U=(U_i)$ and $S=\sum U_i$. We distinguish the ordered list used
for calculations from its decreasing rearrangement $U^\downarrow$.
Write $N_l=\sum_{j<l}C_j$. For $J\to\infty$ keep the first
$N=N_J$ points and let $S_J$ be their sum.

We use auxiliary finite symmetric subsets $\mathcal E_J\subset\R$
containing zero, independent of all the points and counts. They can
also be deterministic. Write $M_0=|\mathcal E_J|$, $M=M_0 3^N$.
For simplicity impose the following conditions, with deterministic
bounds uniform in the auxiliary randomness:
\begin{enumerate}[label=(\roman*)]
\item $\log M_0=o(J)$ and $\max_{z\in\mathcal E_J}|z|=o(1)$.
\item For some $\lambda<\log3$ and each fixed $K$, eventually every
nonzero integer vector $a$ of length at most $K$ with
$\|a\|_\infty\le K$, and all $z_i\in\mathcal E_J$, satisfy
\[
          \sum a_i z_i=0\qquad\text{or}\qquad
          \left|\sum a_i z_i\right|\ge e^{-\lambda J}.
\]
\end{enumerate}
In (ii) it also suffices to require the stated events with
probability tending to one for each fixed $K$, by the diagonal
truncation below. The empty decoration is $\mathcal E_J=\{0\}$.

Form the point process
\begin{equation}\label{list}
    \Xi_J=\sum_{\substack{a\in\{-1,0,1\}^N,\ z\in\mathcal E_J\\
                        a\cdot U+z>0}}
           \delta_{M(a\cdot U+z)} .
\end{equation}
Nontrivial equalities between different labels have probability zero,
by absolute continuity. We use either the original sampling law or
the law reweighted by
\begin{equation}\label{pin}
          k_J(S_J)=L e^{L(S_J+s_J-1)}\ind_{\{S_J+s_J\le1\}},
\end{equation}
then normalized. In the latter case $b=2$, $L\to\infty$,
$s_J=o(1)$ uniformly, and $s_J$ can depend only on the decoration
and other independent auxiliary randomness. This one-sided kernel
has mass one on the line.

\begin{thm}[Local statistics with or without a total constraint]\label{poisson}
Assume (i) and (ii), and let $J\to\infty$. In the original law
$(U^\downarrow,\Xi_J)$ converges jointly to
$(U^\downarrow,\operatorname{PPP}(f_U(0)\,du))$, conditionally Poisson
given the lengths. In the reweighted law the limit is
$(P,\operatorname{PPP}(f_P(0)\,du))$. One can use the truncated
decreasing list instead of the infinite one in both statements.
The normalizing expectation in \eqref{pin} tends to
$\P_{b=2}(S\le1)>0$.
\end{thm}

Here $P$ is the decreasing list obtained from the points on $(0,1]$
by conditioning on $S\le1$ and dividing by $S$. For a summable list
$v$, the function $f_v$ is the continuous density of its signed sum
with independent uniform ternary digits, when that density exists.
The required densities exist by Section~\ref{pos}. The lists use the
$\ell^1$ topology and the point measures use the vague topology on
$[0,\infty)$.

\subsection{The law of the total}
For $0<s\le b$, dilation and the independent absence of points in
$(s,b]$ give
\begin{equation}\label{scaling}
 \P_b\{S\le s,\ U^\downarrow/S\in E\}
      =\frac{s}{b}\,\P_1\{S\le1\}\,\P\{P\in E\}.
\end{equation}
The constant is positive: delete points above a sufficiently small
constant and apply Markov's inequality to the remaining sum.
The total has no atoms, by conditioning on the first nonempty shell.
Equivalently one can take points on $(0,b]$, condition on $S\le b$
and divide by $S$ to obtain the same shape law.
On $(0,b)$ this gives a constant density in the variable $s$ and
an independent normalized shape.

For control of the normalization without restrictions on counts,
the finite process has atom $e^{-J}$ at zero. Off zero its total
has density
\begin{equation}\label{mecke}
             p_J(s)=s^{-1}\P\{s-b\le S_J<s-be^{-J}\}
\end{equation}
up to choices at endpoints. Expand
$\E[S_J g(S_J)]$ by summing over the distinguished point. The
Poisson series cancels its factor of $1/u$, giving
$\int_{be^{-J}}^b \E g(S_J+u)\,du$. This proves \eqref{mecke}.
For $b=2$ the densities are bounded near 1 and converge to
$\P_2(S\le1)$ along every sequence $s\to1$, by $S_J\to S$.
This proves the normalizing assertion, uniformly in $s_J$.
It also allows discarding independent auxiliary events of probability
$o(1)$ even after weighting.

\subsection{Uniform integrability of the pivot factors}
Fix $a_0$ strictly between $\max(1,\lambda)/\log 3$ and 1,
increasing $\lambda$ to a positive value if necessary. For fixed
$H$ restrict to infinite count lists satisfying
\begin{equation}\label{counts}
       a_0 l-H\ \le N_l\le 2l+H\qquad (l\ge1).
\end{equation}
Write $G_H$ for this event and keep $H$ fixed through the moment
argument. These events increase to a set of full probability by the
strong law. We use bounded tests depending on these counts and on
finitely many point coordinates, continuous in the coordinates.
The upper bound gives a deterministic uniform bound on the tail
sum beyond shell $l$ of order $(l+H+1)e^{-l}$.

Fix $q\ge1$. For a factorial moment take $q$ ternary rows sampled
independently and uniformly. In the reweighted case append a
coordinate 1 to each column, representing the total. Let $d=q$
or $q+1$ accordingly. Whenever the columns reach rank $d$, choose
the first $d$ independent ones, at indices $t_1<\cdots<t_d$.
The product of the supremum norms of their point densities is at
most
\begin{equation}\label{pivot}
              C_{d,H}\exp\left(\sum_{i=1}^d(t_i-1)/a_0\right),
\end{equation}
since a point at index $t$ in shell $j$ has $a_0 j-H\le t-1$.
The determinant is a nonzero integer. Conditional on the other
lengths, linear change of variables therefore bounds the joint
density of all the sums by \eqref{pivot}. Its expectation on full
rank is bounded, and the part with $t_d>R$ tends uniformly to zero
as $R\to\infty$. This is Theorem~\ref{rank} with $h=\log3$,
$1/a_0<h$ and delay at least $t_d-1$. More explicitly, take
$1/a_0<s<h$ and bound the expectation on $t_d>R$ by
$C_{d,H}e^{-(s-1/a_0)R}\E e^{sD_N}$ for integral $R$,
using $D_N=\sum_i(t_i-1)$ on full rank.
For $q=0$ in the reweighted case the first point alone gives a
uniform bound depending on $H$ once $J>H/a_0$, which suffices
for the limit.

The same argument applies to any $r$ of the $q$ rows. In particular,
if a rank $r$ system of signed sums independent of the prescribed
total is required to lie in intervals of lengths $O(M^{-1})$,
integration, also with the kernel \eqref{pin} when present, costs
at most $O(M^{-r})$ times its pivot bound. We never replace the
kernel by its supremum.

\subsection{Excluding spurious coincidences}
We call the reweighted law the pinned law. In the pinned law first
impose $S_J>1/2$, before taking moments. For large $J$, the removed
unnormalized mass is at most $L e^{-L/4}=o(1)$. The goal is weak
convergence, and the normalization tends to a positive constant.
Fix bounded intervals $B_1,\ldots,B_q$ on the positive half-line,
allowing left endpoints zero with zero excluded. Count ordered
\emph{distinct} labels with $M(a_i\cdot U+z_i)\in B_i$.
Every window width is $O(1/M)=o(e^{-\lambda J})$ on \eqref{counts}.

Suppose the signed rows on the $N$ large points have rank $r<q$.
Choose $r$ independent rows. Every other row is a linear combination
of these with rational coefficients from a fixed finite set depending
only on $q$, by using a nonsingular minor. The corresponding relation
on the $z_i$ must hold exactly by (ii), after clearing denominators.
A zero, repeated or opposite row is impossible, respectively by
positivity, distinctness, or positivity of both sums. This excludes
$r=0$. In the pinned case the row of ones must be independent of the
signed rows even when $r=q$. Otherwise $S_J$ would be a bounded
linear combination of $o(1)$ quantities.

For $r<q$ at least one further row is given by a linear form other
than zero or a signed coordinate. Such a form cannot take the whole
ternary cube to $\{-1,0,1\}$. Testing coordinate vectors forces ternary
coefficients and choosing signs then forces at most one nonzero
coefficient. Thus one pattern of the $r$ independent rows is absent
at every column. For each possible choice of relations the contribution
is at most
\[
 C_q M_0^q3^{rN}M^{-r}
 \E_{\rm rows}\left[\ind_{\rm missing}\ind_{\rm full}
                C_{r,H}' e^{D_N/a_0}\right].
\]
Here full means rank $r$ (or $r+1$ with the total) for the selected
rows, and the expectation uses independent uniform entries before rank
tests. The prefactor apart from the constant is $M_0^{q-r}=e^{o(J)}$.
The missing-pattern event has probability at most $(1-3^{-r})^N$,
and $N\ge a_0J-H$. H\"older's inequality with an exponent slightly
greater than one on the pivot bound gives exponential decay by
Theorem~\ref{rank}. Choose this exponent $p$ with
$1<p<a_0\log3$. This proves negligibility uniformly on
\eqref{counts}. This step explains why the separation in (ii) matters.

\subsection{The full rank limit}
Take a bounded test $\psi$ of the counts and sorted positions in finitely
many shells, continuous in the positions for each choice of counts.
Keep $G_H$ imposed throughout. Summing over labels gives
a factor $M^q$ times an expectation over iid columns and independent
uniform $z_i$. On full rank distinctness is automatic.

Couple all ternary columns to infinite independent rows. Almost surely
each possible column occurs infinitely often and eventual full rank
holds, also with the row of ones. Fix such counts and columns.
Use the first independent columns to solve for the pivot lengths
when the signed sums without decoration equal $v=(v_1,\ldots,v_q)$
and, in the pinned case, the total equals $s$. The density with the
test inserted is obtained by substituting these solutions in the
test and in the pivot densities, multiplying by the absolute inverse
determinant, and integrating the remaining variables.
As $J\to\infty$, $v\to0$ and, when used, $s\to1$, the solutions
converge to those for the infinite series. No solution hits a shell
endpoint with positive probability: each pivot column has an identical
later nonpivot column, whose length occurs with coefficient $-1$ in
that solution. Thus bounded convergence for fixed columns applies.
Sorting a finite shell is continuous.

Next average over columns and counts. The integrable majorant is
\eqref{pivot} for the infinite first pivot times, by the uniform
estimate above and Fatou's lemma. It bounds the finite full rank
integrand as well. The factor $M^q$ cancels exactly under
$v_i=u_i/M-z_i$, $u_i\in B_i$. In \eqref{pin} put
$s=1-s_J-w/L$, with weight $e^{-w}\,dw$ on $w\ge0$ and the additional
cutoff $s>1/2$. We obtain $\prod_i|B_i|$ times the expected infinite
pivot density at zero, or at $(1,0)$ with total first, with the same
count restriction and test. The endpoint argument proves continuity
of this version of the infinite tested density at every prescribed
right-hand side. It works also for $q=0$, where in the original law
no pivot is needed.

\subsection{Identifying a density at a specified total}
We identify the density without conditioning on a null event. Fix $H$
and let $c=\P_2\{S\le1\}$. Write $D_q(s,v)$ for the infinite joint
density of the total and $q$ independent ternary sums on the same
lengths, weighted by $\ind_{G_H}\psi$. For $\delta>0$, put
\[
 B_\delta(s)=\delta^{-q}\int_{[0,\delta]^q}D_q(s,v)\,dv.
\]
The tested pivot densities are continuous and bounded, so $B_\delta$
is continuous. By \eqref{scaling} and conditional independence, for
almost every $s$ near 1,
\[
 B_\delta(s)=c\,\E\left[\ind_{G_H(sP)}\psi(sP)
 \left(\delta^{-1}\int_0^{\delta/s}f_P(x)\,dx\right)^q\right].
\]
For $q=0$ the product is empty. The upper limit includes the scale
change. The test and count restriction apply to $sP$, not to $P$.

Almost surely $P$ avoids every shell endpoint. Before conditioning and
normalizing, a point equal to a fraction $t\in(0,1)$ of the total
must equal $t/(1-t)$ times the remaining sum. Conditional on counts
and all other lengths, this event has probability zero. The list is
infinite, so fractions at least one are impossible. A countable union
and restriction to $S\le2$ preserve the null event.

The strong law gives $N_l(P)/l\to1$ because normalization shifts the
log cutoff by a finite random amount. For $s\in[3/4,5/4]$ and $l\ge2$,
$N_l(sP)$ lies between $N_{l-1}(P)$ and $N_{l+1}(P)$. Since
$a_0<1<2$, both inequalities in $G_H$ hold for all large $l$,
uniformly in $s$, for each such $P$. The remaining count tests and
the finitely many shells used by $\psi$ have locally constant membership
near one. Their sorted positions vary continuously there. The integral
varies continuously by absolute continuity. For fixed $\delta$ the
integrand is bounded by $\|\psi\|_\infty\delta^{-q}$. Dominated
convergence gives continuity of the right side at one. Take $s\to1$
through the full-measure equality set. This proves the formula at one.
It does not require $G_H$ to be continuous on the whole list space.

With test one at order $q+1$, the same identity bounds the restricted
$(q+1)$-st moments of the box averages uniformly in $\delta$, by the
pivot bound divided by $c$. For $q\ge1$ this gives uniform integrability
of their $q$-th powers. Continuity of $f_P$ at zero and joint continuity
of $D_q$ therefore give
\[
 D_q(1,0)=c\,\E[\ind_{G_H(P)}\psi(P)f_P(0)^q].
\]
For $q=0$ this also gives the restricted mass. Without pinning,
integrate in the sums alone and use the same argument with $U$ and
factor one. The conditional density at zero exists by Section~\ref{pos}.

\subsection{Why factorial moments suffice here}
Encode each shell by its discrete count and its sorted coordinates in
the closed shell. Under $G_H$ each count is at most $2(j+1)+H$.
The product of the resulting finite unions of compact simplices is
compact and metrizable, and $G_H$ is closed there. Keep the restricted
laws as finite measures. At order zero continuous cylinder tests identify
the limiting position marginal $\mu$ by uniform density of their algebra.
It is the restricted shape law times $c$ in the pinned case. No coordinate
hits a shell endpoint, by the argument above or the original continuous
point laws. Counts are discrete. Coordinate cuts at fixed interior points
also have zero boundary mass by the same fraction argument. We do not
assume that $G_H$ itself has null boundary: the restriction is already
part of the measures.

For point measures on $[0,\infty)$, first moments on $[0,m]$ are
uniformly bounded for each positive integer $m$. By Markov's inequality,
choose count bounds with exceptional masses below $\eta2^{-m}$.
Their intersection is relatively compact for vague convergence by
local boundedness of masses. This gives joint tightness. For fixed
$x\ge0$, take a continuous bump between zero and one, equal to one
at $x$ and supported within distance $r$. Its integral against the
point measure is continuous and nonnegative. Lower semicontinuity of
expectations and the first moment limit on the enclosing interval bound
the limiting expected mass at $x$ by
$2r\int f(0)\,d\mu$. Let $r\downarrow0$. This includes $x=0$.

For disjoint bounded rational intervals $I_i$, take a product of falling
factorials of their counts, of total degree $q$. It is continuous almost
surely in any subsequential limit. Its magnitude is bounded by the
$q$-th power of the count on an enclosing compact interval. The factorial
bounds through order $q+1$ control the next ordinary moment by the
Stirling expansion. Truncation passes each tested product to the limit.
Its position marginal as a weighted measure equals
\[
 \prod_i\bigl(|I_i|f(0)\bigr)^{k_i}\,d\mu,
\]
by cylinder uniqueness again. Here $f(0)$ is measurable from the list
as the limit of conditional box averages.

Disintegrate over $\mu$, ignoring the trivial zero-mass case. There are
countably many rational interval families and multi-indices. Outside one
null set all conditional factorial identities hold together. For $t_i\ge0$,
expand $\prod_i(1+t_i)^{\operatorname{count}(I_i)}$ by the binomial
formula. Monotone convergence gives conditional expectation
$\exp(\sum_i t_i|I_i|f(0))$. This finite generating function determines
the independent Poisson laws by uniqueness of power series. The series
converges absolutely on every bounded polydisc. Rational intervals
determine the point measure. No mixed moment determinacy is needed.

The restricted masses increase in the limit to $c$ or one by the strong
law. Compare them with the unrestricted normalization from \eqref{mecke}
before removing $H$. The discarded mass bounds the error for tests bounded
by one. The uniform shell tail on each $G_H$ gives convergence in $\ell^1$
of the length lists by finite-shell approximation. This proves
Theorem~\ref{poisson}. If (ii) holds in probability, first restrict to
the event that it holds through $K_J$ for a deterministic $K_J\to\infty$
chosen by diagonalization. Use \eqref{mecke} for the omitted mass.

\section{From continuous lengths to integer divisors}\label{number}

We prove Theorem~\ref{arith}. The small primes form a decoration of the
continuous model. We retain them exactly because their distinct signed sums
affect the number of ratios, even though their total length is negligible.
We first couple the large primes to the continuous lengths. We then compare
the weights and transfer the joint point-process limit.

The local theorem used below restricts the auxiliary decoration before
factorial moments are taken. When separation holds only in probability,
first restrict to a diagonal event with deterministic $K_J\to\infty$.
For each moment order and fixed $H$, take the limit in $J$ on that event
and on \eqref{counts}. In the pinned case also restrict to $S_J>1/2$
before taking moments. Remove $H$ only after the restricted limits and
their masses are identified. No unrestricted factorial-moment convergence
is used.

\subsection{Sampling integers by a change of weight}
Take
\[
 L=\log x,\quad T=\log L,\quad b=2,\quad
 J=\left\lfloor\log(bL/T^4)\right\rfloor,\quad B=bLe^{-J}.
\]
Then $T^4\le B<eT^4$ and $J=T-O(\log T)$. For $p\le e^B$, take
independent geometric exponents $V_p$ with probabilities
$(1-1/p)p^{-a}$, $a\ge0$, and put $m=\prod_{p\le e^B}p^{V_p}$.
For $e^B<p\le e^{bL}$, take independent Poisson counts with means
$1/p$, independently of $m$. Let $n$ be the product of all these factors.

On the event that no large prime repeats, every allowed integer has
probability $c_x/n$, where $c_x$ does not depend on the integer. Weighting
by
\begin{equation}\label{weight}
 L(n/x)\ind_{\{n\le x\}}
\end{equation}
and normalizing therefore gives a uniform integer up to $x$, subject to
the same exclusion. A large-prime repeat has probability $O(e^{-B})$ in
both the product model and the uniform integer model. Its unnormalized
weighted cost is $O(Le^{-B})$. We verify the positive limiting normalizer
below.

\subsection{Coupling above the cutoff}
Johnston and Yang \cite[Corollary 1.3, equation (1.6)]{JY} prove
$|\pi(t)-\operatorname{li}(t)|\le 9.59t(\log t)^{0.515}
\exp(-0.8274\sqrt{\log t})$ for $t\ge2$. After decreasing the exponent
constant, partial summation gives
\begin{equation}\label{primes}
 \sup_{v\ge B}\left|
 \sum_{e^B<p\le e^v}\frac1p-\log(v/B)\right|
 \ll e^{-c\sqrt B}
\end{equation}
for some $c>0$. Indeed, with $E(t)=\pi(t)-\operatorname{li}(t)$,
the difference is
\[
 \frac{E(e^v)}{e^v}-\frac{E(e^B)}{e^B}
 +\int_{e^B}^{e^v}\frac{E(t)}{t^2}\,dt.
\]
The integral is bounded by a constant times
$(1+\sqrt B)e^{-c\sqrt B}$. The same bound holds at one-sided limits
of prime jumps. We allow $c$ to decrease in subsequent estimates.

Couple the large-prime labels $\log p/L$, with repetitions, to the
$N_J$ continuous points in the first $J$ shells. Their total intensities
differ by $O(e^{-cT^2})$. Use a common Poisson count for the lesser
intensity and an independent excess count. For common points use the
same uniform quantile. The normalized distribution functions differ
by $O(e^{-cT^2}/J)$, while the continuous quantile
$(B/L)e^{Ju}$ has derivative at most $bJ$. At a discrete jump, use both
one-sided distribution limits to bracket the quantile between the
corresponding continuous quantiles.

After pairing the lists, outside an event of probability $O(e^{-cT^2})$,
the counts agree, $N_J\le T^3$, and the sum of absolute differences is
at most
\begin{equation}\label{err}
 \Delta_T=e^{-cT^2}.
\end{equation}
The Poisson upper-tail bound supplies the count restriction, after another
decrease of $c$. Supply the later shells independently. The coupling is
independent of the small primes.

\subsection{The small primes}
Define the decoration and shift by
\[
 \mathcal E_J=\left\{L^{-1}\sum_{p\le e^B}a_p\log p:
 a_p\in\Z,\ |a_p|\le V_p\right\},\qquad s_J=\log m/L.
\]
Unique factorization gives $M_0=|\mathcal E_J|=M(m)$. With probability
tending to one,
\begin{equation}\label{small}
 \Omega(m)=\sum V_p\le(\log T)^2,\qquad \log m\le B^2.
\end{equation}
Indeed, $\E V_p=1/(p-1)$. Applying \eqref{primes} from a fixed
large lower cutoff gives $\sum_{p\le e^B}1/p=\log B+O(1)$.
Partial summation then gives $\sum_{p\le e^B}(\log p)/p=O(B)$.
Thus $\E\Omega(m)=O(\log B)$ and $\E\log m=O(B)$, so Markov's
inequality gives \eqref{small}.
On this event $\log M_0\le(\log3)(\log T)^2$. We also need
$\P(\log m>L/4)=o(1/L)$. For $t=1/(2B)$,
\[
 \log\E m^t
 =\sum_{p\le e^B}\log\frac{1-1/p}{1-p^{t-1}}
 \ll B^{-1}\sum_{p\le e^B}\frac{\log p}{p}\ll1.
\]
Markov's inequality gives the stronger bound $O(e^{-L/(8B)})$.

We next establish the separation required by the local theorem. Fix
$K\ge1$ and let $u/(\log T)^4\to\infty$. With probability tending to
one, no nonzero integer vector $(c_p)$ satisfies
\begin{equation}\label{sep}
 |c_p|\le K^2V_p,\qquad
 \left|\sum c_p\log p\right|\le e^{-u}.
\end{equation}
Work under \eqref{small} and put $A=(\log T)^2$ and
$w=u/(4K^2A)$. If all participating primes have $\log p\le w$, the
unequal numerator and denominator of the corresponding rational number
are at most $e^{u/4}$. Its absolute logarithm is at least $e^{-u/4}$.

Otherwise distinguish a participating prime $p>e^w$ and write
$m=p^am'$ with $p\nmid m'$. For fixed $m'$, there are at most
$(2K^2+1)^A$ choices of coefficients away from $p$ and $O_K(A^2)$ choices
of $a,c_p$ with $c_p\ne0$. For each choice $\log p$ lies in an interval
of length at most $2e^{-u}$. Even summing over all integers, the sum of
$1/p$ in this interval above $e^w$ is $O(e^{-u}+e^{-w})$. The probability
of each product is at most $1/(pm')$, and the harmonic sum over the
remaining smooth products is $O(B)$, since
$\prod_{p\le e^B}(1-1/p)^{-1}=\exp(\sum_{p\le e^B}1/p+O(1))$.
Thus the union bound is
\[
 O_K\!\left(BA^2(2K^2+1)^A(e^{-u}+e^{-w})\right)=o(1).
\]
The same estimate holds for any upper cutoff whose logarithm lies between
$T^4$ and $eT^4$.

Choose $0<\zeta<\log3-1$, set $u=\zeta T$, and choose
$1+\zeta<\lambda<\log3$. A combination of at most $K$ decorations with
coefficients bounded by $K$ has coefficients as in \eqref{sep}. After
division by $L=e^T$, its nonzero absolute value exceeds $e^{-\lambda J}$
for large $T$, since $J/T\to1$.

\subsection{Comparing the weights and the point processes}
The expected absolute difference between \eqref{weight} and the continuous
weight \eqref{pin} tends to zero. Coupling failures and the event
$\log m>L/4$ cost $o(1)$ using the bound $2L$. Elsewhere the arguments
$\log n/L$ and $S_J+s_J$ differ by at most $\Delta_T$. Away from a
crossing of 1, the weight difference is at most $L^2\Delta_T$.
Conditional on the small primes with $s_J\le1/4$, the total-density
identity \eqref{mecke} bounds the crossing probability by $O(\Delta_T)$.

The same identity bounds the conditional density of $S_J$ by 2 on
$[1/2,3/2]$. Below $1/2$, the kernel is at most $Le^{-L/4}$ for large
$J$. Hence the conditional mean of \eqref{pin} is uniformly bounded
when $s_J\le1/4$. Independent auxiliary exceptions of probability $o(1)$
therefore have weighted cost $o(1)$, not merely $O(L)$. In particular,
the diagonal separation restriction is imposed before applying the
fixed-$H$ moment argument. By \eqref{mecke} the normalizer tends to
$\P_2(S\le1)>0$. The normalized laws on the coupling space differ by
$o(1)$ in total variation.

Under the pinned law $S_J+s_J\to1$ in probability. At fixed $H$ the
count bound gives $N\le2J+H$ and $M\Delta_T=o(1)$. The order-zero
calculation permits $H$ to increase after taking the limit. With no
large-prime repeat, $M=M(n)$. The signed exponent vectors give exactly
the logarithms of the distinct ratios divided by $L$. Pair each nonzero
vector with its negative before perturbing, then take one absolute value
per pair. Unique factorization excludes other zero sums in the discrete
model, and absolute continuity excludes them in the continuous model.
Each paired point moves by at most $M\Delta_T$, even if its sign changes.

The local theorem gives tightness of the number of continuous points
in each compact interval. After the dilation by $L/\log n$ tends to 1,
only points in a fixed larger compact interval can contribute to a
compactly supported test. Uniform continuity transfers the point process.
The small primes contribute at most $s_J$ to the $\ell^1$ norm of the
length list. Sorting cannot increase its $\ell^1$ discrepancy. The
coupling therefore transfers both coordinates jointly. Removing $n=1$
costs $o(1)$ in total variation. This proves \eqref{cox}. The void
probability gives the minimum law because the limit has no fixed atoms.

\begin{cor}\label{geo}
For independent geometric exponents through $y$, put
$m_y=\prod_{p\le y}p^{V_p}$. Then
\[
 \frac{M(m_y)E(m_y)}{\log y}\ \cv\ W,\qquad
 \P(W>u)=\E\exp(-u f_U(0)),\quad u\ge0,
\]
where $U$ has intensity $dv/v$ on $(0,1]$. Also
$\log m_y/\log y\cv S$. In particular $W$ is finite and strictly
positive almost surely. Set $E(1)=+\infty$.
\end{cor}
\begin{proof}
Repeat the coupling with $L=\log y$, $b=1$, and no weight. Above $e^B$,
the geometric exponents and independent Poisson counts differ in total
variation by $O(\sum_{p>e^B}p^{-2})$. Compare the masses at zero and one
and bound both tails. The same decoration and displacement estimates
apply. Use the original-law part of Theorem~\ref{poisson} and $S_J\to S$.
\end{proof}

\section{The small-divisor threshold and the location of the minimum}

We prove Theorem~\ref{EHthm} and the following joint assertion. For any
choice of minimizing pair, let $d_*$ be its smaller divisor, with value 2
if no pair exists. Then
\begin{equation}\label{location}
 \left(\frac{-\log R(n)}{(\log3)\sqrt T},
 \frac{\log\log d_*}{T}\right)
 \ \cv\ \left(\max_{0\le t\le1}B(t),
 \mathop{\rm argmax}_{0\le t\le1}B(t)\right).
\end{equation}
The second marginal has the arcsine law. The factor $(\log d)^\alpha$
removes the deterministic drift in the logarithm of the local spacing.

\subsection{The process of prime counts}
For $v\in[0,T]$, write $m(v)$ for the part of $n$ supported on primes
at most $\exp(e^v)$. Set
\[
 y=x^{1/T^4},\qquad v_y=T-4\log T,\qquad
 Z_x(t)=\frac{\log M(m(tT))-(\log3)tT}{(\log3)\sqrt T}.
\]
We claim that $Z_x\cv B$ in the Skorokhod space on $[0,1]$.

First, the exponent vector through $y$ for a uniform integer has total
variation distance $o(1)$ from the independent geometric model. For
each $y$-smooth $m\le\sqrt x$, count multiples $ml$ with $l\le x/m$
and no prime factor through $y$. Apply upper and lower Bonferroni sums
at consecutive orders $k,k+1$, where $k=\lfloor T^2\rfloor$. Summed
over $m\le\sqrt x$, the rounding error is at most
$(k+2)x^{-1/2+(k+1)/T^4}$ when we divide by $x$ rather than
$\lfloor x\rfloor$. This normalization costs another $O(1/x)$ in total.
Indeed, each order $i$ has at most $y^i$ prime tuples. Without rounding,
the two sums bracket $m^{-1}\prod_{p\le y}(1-1/p)$ and differ by at most
$m^{-1}(\sum_{p\le y}1/p)^{k+1}/(k+1)!$. Thus the remaining error is
$O(e^T(2eT/(k+1))^{k+1})$. Both tend to zero. The prime estimate and
partial summation give $\sum_{p\le y}1/p\le2T$ and the harmonic sum
over $y$-smooth integers $O(\log y)$. In both models the tail
$m>\sqrt x$ is $o(1)$, since $\E\log m(v_y)=O(\log y)$.

In the geometric model, occupied-prime indicators are independent
Bernoulli variables of means $1/p$. Couple them to independent Poisson
counts with expected sum of absolute differences $O(\sum_p p^{-2})$.
Their partial sums have the law of a unit-rate Poisson process at times
$\sum_{p\le\exp(e^v)}1/p=v+O(1)$.

We give the clock argument directly. For a unit-rate Poisson process $N$,
put $X_T(t)=(N(Tt)-Tt)/\sqrt T$. An increment over length $h$ has log
characteristic function
\[
 Th\big(e^{iu/\sqrt T}-1-iu/\sqrt T\big)\longrightarrow -hu^2/2.
\]
Independent increments give convergence on every finite grid to Brownian
motion. On each of $k$ equal intervals, the fourth moment of the increment
is $3/k^2+1/(kT)$. Fix $\rho>0$. Conditioning on a first crossing on a
finite grid and applying Jensen's inequality to the terminal increment,
then using right continuity, bounds the probability of a change exceeding
$\rho$ by that fourth moment divided by $\rho^4$. Thus the uniform
distance to the linear interpolant exceeds $2\rho$ with probability at
most $(3/k+1/T)/\rho^4$. Let $T\to\infty$, then $k\to\infty$, and then
$\rho\downarrow0$. Brownian interpolants converge uniformly almost surely.
This proves $X_T\cv B$. The same limit holds after a deterministic time
change uniformly close to the identity: for fixed $k$, the random
interpolant slopes are tight. Center at the changed clock before scaling.
A bounded clock excess at 1 contributes only a tight Poisson count.

The stopped part above
$v_y$ loses at most $4\log T$ in deterministic centering and has
$O(\log T)$ expected occupied primes. Finally,
\[
 \bigl|\log M-\log3\cdot\#\{p:V_p>0\}\bigr|
 \le(\log3)\sum_p(V_p-1)_+.
\]
The right side has bounded expectation in either model. These comparisons
prove the claim. In particular $\Omega(n)=O_{\P}(T)$.

\subsection{A lower bound for the maximum}
Write $A_x=-\log R(n)$ and $a_T=(\log3)\sqrt T$. For each fixed
$0<t<1$, with probability tending to one,
\begin{equation}\label{lower}
 A_x\ge a_TZ_x(t)-O_{\P}(1).
\end{equation}
The cutoff at $tT$ lies below $y$ eventually. Corollary~\ref{geo} and
the coupling give
\[
 \log E(m(tT))=tT-\log M(m(tT))+O_{\P}(1),\qquad
 \log m(tT)=O_{\P}(e^{tT}).
\]
The drift $1-\log3$ is negative, so the log gap tends to zero in
probability. The realizing pair has smaller divisor at least 2 with high
probability. Its ratio minus one is at most twice its log gap. The bound
on the smaller divisor gives \eqref{lower}, since $1+\alpha=\log3$.
This holds simultaneously on every fixed finite interior grid. Along
nested dense grids, the Brownian maximum is positive almost surely.
Consequently $\P(A_x>C)\to1$ for each fixed $C$.

\subsection{Controlling all pairs}
Fix $\epsilon>0$ and put $h_x=e^{-\epsilon\sqrt T}$. A ratio at least
2 has weighted gap at least $(\log2)^\alpha$. For a smaller ratio,
reduce to lowest terms. This strictly decreases the weight when a common
factor is removed, and the smaller divisor remains at least 2. Let $p$
be the largest prime in the reduced ratio and $d$ its smaller divisor.

If $p>y$, then $\log d\ge\log y-\log2$. Theorem~\ref{arith} gives,
uniformly over these pairs,
\[
 \begin{aligned}
 -\log\big((d'/d-1)(\log d)^\alpha\big)
 &\le -\log E(n)-\alpha\log(\log y-\log2)\\
 &\le a_TZ_x(1)+O_{\P}(\log T).
 \end{aligned}
\]
Here $\log n/\log x\to1$, and the normalized minimum in
Theorem~\ref{arith} is tight and bounded away from zero in probability.

For $p\le y$, work in the coupled geometric model. When $\log p\le T^4$,
the separation estimate \eqref{sep}, with $K=1$ and
$u=\epsilon\sqrt T/2$, excludes weighted gaps below $h_x$ with high
probability. Above this range, repeated primes have probability $o(1)$.
Group the remaining primes into shells $j=\lfloor\log\log p\rfloor$.
Put $v_j=\min(j+1,v_y)$ and $m_j=m(v_j)$. With probability tending to
one, no shell contains a participating largest prime for which
\begin{equation}\label{bad}
 |\log(d'/d)|\le h_xe^j/M(m_j).
\end{equation}

To prove this, take a fresh geometric product $m'$ through cutoff $v_j$.
The law with a distinguished prime $p$ at exponent one is obtained by
inserting $p$ into $m'$ and weighting by $\ind_{p\nmid m'}/p$. Restrict
to $M(m_j)\le e^{3T}$ for all shells. This costs $o(1)$ by monotonicity
and tightness of the centered terminal count. Drop the indicator and use
the larger width $h_xe^j/M(m')$, retaining $M(m')\le e^{3T}$.

For fixed $m'$, at most $M(m')$ signed logarithms and two signs for $p$
each restrict $\log p$ to an interval of length $2h_xe^j/M(m')$.
The reciprocal-prime sum on each such interval is
$O(h_x/M(m')+e^{-cT^2})$ by \eqref{primes}. Endpoint inclusions cost at
most $2e^{-T^4}$. Summing over $O(T)$ shells gives
$O(T(h_x+e^{3T-cT^2}))=o(1)$. This does not condition the prime on a
random denominator.

In these shells $\log d\ge e^j-\log2$. Thus, with probability tending
to one, all such weighted gaps satisfy
\[
 \begin{aligned}
 -\log\big((d'/d-1)(\log d)^\alpha\big)
 &\le \log M(m_j)-(\log3)j+\epsilon\sqrt T+O(1)\\
 &\le a_TZ_x(v_j/T)+\epsilon\sqrt T+O(1).
 \end{aligned}
\]

\subsection{Passage to the maximum}
For a minimizing pair of ratio below 2, let $t_x$ be 1 in the large-prime
case, 0 in the tiny-prime case, and $v_j/T$ otherwise. Use 0 on the
negligible event with no such minimizer. The preceding bounds imply, for
every $\epsilon>0$, that
\[
 (A_x/a_T-Z_x(t_x))_+\longrightarrow0
 \quad\text{in probability}.
\]
The minimizing pair is reduced on the same high-probability event.
The inequalities $\log p-\log2\le\log d_*\le\Omega(n)\log p$ imply
$T^{-1}\log\log d_*-t_x\to0$ in probability. This also holds in the
first and last ranges, whose log-log widths are $O(\log T)$.

The upper bound and \eqref{lower} give tightness of the normalized
values. In every joint subsequential limit of path, value, and time, the
value is at least $B(t)$ at every rational interior time and at most the
path at the limiting time. To see uniqueness of the Brownian maximizer,
split at a rational $t\in(0,1)$. Measured from $B(t)$, the two maxima
are independent by independent increments and time reversal on the left.
By reflection they have laws $\sqrt t\,|G_1|$ and $\sqrt{1-t}\,|G_2|$,
so ties have probability zero. Two distinct maximizers would give a tie
at some rational split. Continuity and uniqueness now identify both
coordinates of \eqref{location}. Reflection gives the half-normal maximum,
and the same split at any fixed $0<t<1$ gives
\[
 \P(\operatorname{argmax}B\le t)
 =\P\bigl(\sqrt t\,|G_1|>\sqrt{1-t}\,|G_2|\bigr)
 =\frac2\pi\arcsin\sqrt t,
\]
where $G_1,G_2$ are independent standard normal variables.

Finally, $R(n)<\eta(x)$ is the event $A_x>\log(1/\eta(x))$.
Tightness gives sufficiency of the stated criterion. Any bounded
subsequence of normalized thresholds gives a positive lower limit along
that subsequence, by the unbounded half-normal tail. The convention
$\max(1,\log d)$ changes only bounded small-divisor cases. For $d=1$
the regularized gap is at least 1, and for $d=2$ both conventions give
a gap at least $(\log2)^\alpha/2$. They need not agree pointwise, but
their events agree eventually at each fixed positive normalized threshold.
Continuity at zero completes the comparison and proves
Theorem~\ref{EHthm}.

\section*{Acknowledgments}
Beyond, the research system operated by Nth Research Collective, assisted with proof development, literature searches, checking and drafting. The author takes responsibility for the contents. This preprint has not undergone peer review.

\end{document}